\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\repo}{https://github.com/AndreyBobrov/queens-cover}
\newcommand{\lean}[1]{\texttt{#1}}
\title{Queen domination on boards of side $4k+1$:\\ $(n+1)/2$ queens do not suffice for $n>2345$}
\author{Andrey Bobrov\thanks{Contact: \href{mailto:bobrov.andrey@gmail.com}{\texttt{bobrov.andrey@gmail.com}} or
\url{\repo/issues}. The mathematics and the Lean code were produced by AI
models under the author's direction; see Section~\ref{sec:method}.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
For $n=4k+1$ at least $2k+1=(n+1)/2$ queens are needed to dominate the $n\times n$ board, and this
number is attained for many~$n$, the largest known being $n=2033$. We prove that it is not attained
for any $n=4k+1>2345$: every dominating set then has at least $2k+2$ queens. Nothing is assumed about
the placement. It was known that equality fails for all sufficiently large~$n$; independently of this
work, Dubiel recently proved it for $n\ge3953$. The proof splits into two cases. If all rows of one parity and all columns of one parity
are occupied, a weighting of lines gives a contradiction. Otherwise we study the outermost empty row and
show that its first empty neighbours can be neither far from it nor close to it. The theorem is
completely formalised in Lean~4 with Mathlib. We describe the argument, give full proofs of its central
counting steps, and say precisely what was checked, by which programs, and what no human has checked.
\end{abstract}

\noindent\textbf{MSC 2020:} 05C69, 00A08, 68V20. \textbf{Keywords:} queen domination, queen's graph, chessboard, Lean.

\section{Introduction}\label{sec:intro}

A queen on the $n\times n$ board covers its own square and all squares in its row, its column and its two
diagonals. Queens do not block each other. This changes nothing, since a square behind another queen is
covered by that queen. A set of queens \emph{dominates} the board if it covers every square, and
$\gamma(Q_n)$ denotes the least size of a dominating set.

The general lower bound $\gamma(Q_n)\ge (n-1)/2$ is due to Raghavan and Venkatesan and, independently, to
Spencer; see~\cite{RV,WeakleyEven}. Equality holds only for $n=3$ and $n=11$~\cite{WeakleyLB,FW}. Hence for $n=4k+1$
\[
  \gamma(Q_{4k+1})\ \ge\ 2k+1=\frac{n+1}{2}.
\]
This is often an equality: it was known for all $k\le 32$~\cite{OW}, and placements with $2k+1$ queens
are now known for every $n=4k+1\le 1385$ and for a number of larger boards up to $n=2033$
(Section~\ref{sec:below}). Our result is that the list ends at $2345$ at the latest.

\begin{theorem}\label{thm:main}
Let $n=4k+1>2345$. Then $\gamma(Q_n)\ge 2k+2$. In other words, no set of $(n+1)/2$ queens dominates the
$n\times n$ board.
\end{theorem}

There is no hypothesis on parity, symmetry or mutual attacks. The statement checked by Lean is the
following; it uses no definitions beyond Mathlib.

{\small
\begin{verbatim}
theorem QueensCover.card_gt_of_dominates (k : ℕ) (hk : 2345 < 4 * k + 1)
    (C : Finset (ℤ × ℤ))
    (on_board : ∀ c ∈ C, 0 ≤ c.1 ∧ c.1 ≤ 4 * k ∧ 0 ≤ c.2 ∧ c.2 ≤ 4 * k)
    (dominates : ∀ x y : ℤ, 0 ≤ x → x ≤ 4 * k → 0 ≤ y → y ≤ 4 * k →
      ∃ c ∈ C, x = c.1 ∨ y = c.2 ∨ y - x = c.2 - c.1 ∨ x + y = c.1 + c.2) :
    2 * k + 1 < C.card
\end{verbatim}
}

\paragraph{Earlier and related work.}
That the equality $\gamma(Q_{4k+1})=2k+1$ fails for all large $k$ follows from several results of 2026.
Kong~\cite[Theorem~2.3]{KongOrth} proved it for \emph{orthodox} placements, those that occupy all rows of one parity and
all columns of one parity, for $n\ge 400001$; the proof is formalised in Lean.
Korsky~\cite[Theorem~1.1]{Korsky} proved $\gamma(Q_n)\ge(1/2+c)n$ for some $c>0$ and all large~$n$.
Babichev and Babicheva~\cite[Theorem~1.1]{BB} determined the limit $\gamma(Q_n)/n\to C\approx 0.500458$; see also
Kong~\cite{KongLimit}. These results give no explicit threshold for arbitrary placements.
Babichev and Babicheva~\cite[Theorem~1.4]{BB} and Kong~\cite[Theorem~1.2]{KongLimit} also proved that for all large $n$ every dominating set of
nearly minimum size is orthodox; a conjecture of this kind goes back to the thesis of Neuhaus~\cite{Neuhaus}. So for large $n$
the second of our two cases was known not to occur.
Davies~\cite[Theorem~1]{Davies} settled the analogous question for even boards with $n/2$ queens: the largest such
board has side~$238$.

Dubiel~\cite[Corollary~1]{Dubiel} proved, with a Lean formalisation, that $\gamma(Q_n)\ge\lfloor n/2\rfloor+2$ for every
$n\ge 3953$, whatever the residue of~$n$, and that $3953$ cannot be replaced by a smaller number in that
statement, because $\gamma(Q_{3952})=1977$. For $n=4k+1$ this gives the conclusion of
Theorem~\ref{thm:main} from $n=3953$ on. The two results are independent of each other. An earlier version of ours, in
which the last steps rested on computer programs and not yet on Lean, is cited in~\cite{Dubiel}.

We do not know whether $2345$ is the right value. On the board of side $2345$ our method for the first
case stops, since there is a set of lines that no weighting excludes (Section~\ref{sec:parity}); whether
a placement exists there is open.

\section{Notation and the count on the frame}\label{sec:frame}

Let $n=4k+1$ and suppose that $2k+1$ queens dominate the board. Number the columns $x$ and the rows $y$.
A \emph{difference} is a diagonal on which $y-x$ is constant, a \emph{sum} one on which $x+y$ is
constant. A row or column is \emph{empty} if it contains no queen; a line of any kind is \emph{occupied}
if it contains one. Let $E$ and $F$ be the sets of empty columns and rows. Then $|E|,|F|\ge 2k$. There
are at most $2k+1$ occupied differences and at most $2k+1$ occupied sums.

The \emph{frame} is the boundary of the rectangle spanned by the outermost empty rows and columns. Both
its sides have length at least $2k-1$. Its four sides are called \emph{edges}.

\begin{definition}
Take a square on an empty line. It \emph{needs} one occupied diagonal if its row and its column are both
empty, and none otherwise. Its \emph{loss} is the number of occupied diagonals through it minus the number
it needs.
\end{definition}

Losses are non-negative because the board is dominated.

The next lemma is a form of the known perimeter argument; see \cite[Lemma~2.1]{Korsky}, where it is attributed
to Karandikar and Dutta~\cite{KD}.

\begin{lemma}\label{lem:frame}
The losses of all squares of the frame add up to at most $8$. After the lowest $i$ empty rows are
discarded, the losses on the new frame add up to at most $8+2i$.
\end{lemma}
\begin{proof}
Let $E$ and $F$ be the sets of empty lines that are kept. The frame contains exactly $2|E|+2|F|-4$ squares
of $E\times F$, and each needs one diagonal. A diagonal meets the boundary of a rectangle in at most two
squares, so there are at most $2(4k+2)$ incidences. The losses are therefore at most
$8k+8-2|E|-2|F|$, and $|E|+|F|\ge 4k-i$.
\end{proof}

A diagonal through a corner that meets the frame only there contributes one incidence and not two. Hence
the bound $8$ also holds if losses at corners are counted twice, once for each side. In Lean this is
\lean{kray\_ravenstvo} and \lean{chetyre\_storony}.

\begin{definition}
For an edge, $l$ is the sum of the losses on its squares. The number $\sigma$ is $l$ plus the losses on the
two adjacent sides of the frame at distances $1,\dots,k-1$ from it. An edge is \emph{good} if $l\le2$ and
$\sigma\le4$, or if $l=\sigma=3$.
\end{definition}

\begin{lemma}\label{lem:good}
There is a good edge.
\end{lemma}
\begin{proof}
The frame is at least $2k-1$ high, so the values of $\sigma$ for the bottom and the top edge count
different squares and add up to at most $8$. The same holds for left and right. Suppose that no edge has
$l\le2$ and $\sigma\le4$. One of the bottom and top edges, say the bottom, has $\sigma\le4$ and therefore
$l\ge3$. Likewise, say, the left edge has $l\ge3$. The four values of $l$ add up to at most $8$, so the top
edge has $l\le2$ and hence $\sigma\ge5$. So the bottom edge has $\sigma\le3$, and $3\le l\le\sigma$ gives
$l=\sigma=3$.
\end{proof}

We turn the board so that a good edge is at the bottom, and shift coordinates so that its line is row $0$
and the outermost empty columns are $0$ and~$W$. If the first three empty rows are $0<a<b$, we call
$(a,b)$ the \emph{beginning} of the edge.

\section{The first case: parity}\label{sec:parity}

\begin{theorem}\label{thm:parity}
Let $n=4k+1>2345$. If a set of queens dominates the board and occupies all rows of one parity and all
columns of one parity, then it has more than $2k+1$ queens.
\end{theorem}

This is \lean{granica\_2345} in Lean. We sketch the proof. Its two ingredients are not new:
second moments were used by Weakley~\cite{WeakleyLB} and by Kong~\cite{KongOrth}, and weights of lines by Kong. What is
new is the precision needed to reach $2349$. Put the origin at the centre of the board. For
the queens $(x,y)$ with $d=y-x$ and $s=x+y$ one has the parallelogram law
$2\sum x^2+2\sum y^2=\sum d^2+\sum s^2$. Together with the domination condition and the parity condition
it determines the occupied diagonals almost completely: in each residue class they fill an interval around
the centre, and at most four further lines are free to vary. So for each $n$ there is an explicit finite
family of possible sets of lines.

Such a set is refuted by weights. Assign a real weight to every line so that the four lines
through a square have total weight at most~$1$, for every square on which a queen can stand, with one or two exceptional
queens for some parities, which are treated separately. Summing over the queens, the occupied lines, each
counted with the number of its queens, have total weight at most the number of queens, up to that correction. We use one explicit
system of weights for all~$n$, built from pieces of parabolas in the distance from the centre. For
$n\ge2349$ every possible set of lines has total weight above $2k+1$, which is a contradiction; just above
the threshold this needs a short separate check. For
$n=2345$ there is a set of lines that no weights refute.

\section{The second case: an overview}

From now on $k\ge587$, and we suppose that $2k+1$ queens dominate the board but violate the parity
condition. We call such a placement a \emph{violator} and derive a contradiction. The steps are as follows.

\begin{enumerate}
\item Empty lines are almost equally distributed among residue classes (Proposition~\ref{prop:classes}).
\item At no corner does the frame have $126$ consecutive occupied diagonals of the family entering it (Proposition~\ref{prop:corner}).
\item A good edge cannot have its first empty rows far apart (Theorem~\ref{thm:T}). This leaves finitely
many beginnings $(a,b)$, the same for all~$n$.
\item For the remaining ones with $b\ge6$, except four small pairs, the structure of row $0$ leads to
too few empty columns (Theorem~\ref{thm:beginnings}).
\item The fourteen smallest beginnings are excluded by a finite automaton (Proposition~\ref{prop:auto}).
\end{enumerate}

\begin{proposition}\label{prop:classes}
For a violator and $1\le m\le0.039n$, every residue class modulo $m$ contains at most $2k/m+2+2/m$ empty
columns, and likewise at most that many empty rows. For $n=2349$ the range is $m\le91$.
\end{proposition}
\begin{proof}[Idea of proof]
Let $A_i$ be the number of empty columns in class $i$, and $B_j$ the number of empty rows in class~$j$. If
both are positive, the squares where these lines cross are covered only by sums of class $i+j$ and
differences of class $j-i$. Let $S_{i+j}$ and $D_{j-i}$ be the numbers of these. Counting on the frame of
these lines alone, as in Lemma~\ref{lem:frame}, gives
\[
  A_i+B_j\ \le\ S_{i+j}+D_{j-i}+2 .
\]
Suppose first that every class of rows contains an empty row. Sum over all~$j$. Each class of sums and each
class of differences occurs once, so $mA_i+2k\le 4k+2+2m$, which is the claim. Classes without empty lines
need a separate argument. If there are few of them the inequality can be rescued, and there cannot be many:
the set of such classes would be almost invariant, on average over the queens, under reflection in the
column of a queen, and the columns of the queens are too different for that. The quantitative form reduces
to one inequality in two variables, which is verified on twelve boxes in exact arithmetic. In Lean:
\lean{lemma\_razmery39}.
\end{proof}

\begin{proposition}\label{prop:corner}
Consider a corner of the frame of a violator and the family of diagonals whose member through the corner enters the
frame: the differences at the lower left corner, for example. In this family, $126$ consecutive diagonals,
counted from the one through the corner to either side, are never all occupied. Moreover, the rows
$0,2,4,\dots,52$ of an edge are not all empty.
\end{proposition}
\begin{proof}[Idea of proof]
Otherwise almost all lines near all four corners are empty. The occupied differences and the occupied
sums then form, up to a few exceptions, intervals, and the queens lie in a rhombus. Near the corners of the
rhombus there is not enough room for the required number of different rows and columns; a comparison of second
moments makes this precise. The second statement is derived from the first: such rows would force a
long interval of occupied differences at a corner. In Lean: \lean{net\_ugla} and \lean{reshetka}.
\end{proof}

\section{Three empty rows}\label{sec:T}

This section gives a complete proof of the rule that excludes most beginnings. Fix a good edge in the
position described in Section~\ref{sec:frame}, with losses $l$, and put $\tau=4$ if $l\le2$ and
$\tau=3$ if $l=3$, so that $\sigma\le\tau$. For an empty row $f$ let $\nu(f)$ be the number of empty rows below it. For a row $g$
put $\tau_g=\tau$ if $g\le586$ and $\tau_g=8$ otherwise. \emph{Side losses} are losses on the
columns $0$ and $W$.

\begin{lemma}\label{lem:rowloss}
Let $f<g$ be empty rows. The losses of row $f$ on the squares inside the frame together with the side losses on the rows strictly between
$f$ and $g$ are at most $2\nu(f)+\tau_g$.
\end{lemma}
\begin{proof}
Discard the $\nu(f)$ empty rows below $f$. All the squares in question lie on the new frame, and
Lemma~\ref{lem:frame} gives the bound $2\nu(f)+8$. Now let $g\le586\le k-1$. Compare row $f$ with row~$0$.
Both have the same empty columns. Row $f$ meets the differences from $f-W$ to $f$, row $0$ those from $-W$ to
$0$. The differences $1,\dots,f$, which are new, cross column $0$ in the rows $1,\dots,f$. The new sums cross
column $W$ in the same rows. In an occupied row each such diagonal is a side loss, and exactly $\nu(f)$ of the
rows $1,\dots,f$ are empty. So row $f$ has at most $l+2\nu(f)$ losses plus the side losses in the rows
$1,\dots,f$. Adding the side losses between $f$ and $g$, we obtain at most $2\nu(f)+\sigma\le2\nu(f)+\tau$.
\end{proof}

\begin{definition}
Let $f<g$ be empty rows. They \emph{conflict} in column $X$, $0\le X\le W$, if row $f$ has an occupied difference there and
row $g$ has no occupied sum, or if row $f$ has an occupied sum there and row $g$ has no occupied difference.
We call these conflicts of the first and of the second kind. A conflict is \emph{visible} if its diagonal through row
$f$ also meets row $0$ inside the frame.
\end{definition}

\begin{lemma}\label{lem:runs}
Let $f<g$ be empty rows and $\delta=g-f$. Count the residue classes of columns modulo $\delta$ that contain a
conflict of the first kind, and those that contain one of the second kind. The sum $J$ of these two numbers is
at most $2\nu(g)+\tau_g$.
\end{lemma}
\begin{proof}
Consider a conflict of the first kind in column $X$, and suppose that the square $(X,f)$ has no loss.
Column $X$ is empty, since in an occupied column the difference would be a loss. There is no occupied
sum through $(X,f)$. The square $(X,g)$ must be covered, not by a sum, so by a difference. This difference
meets row $f$ in column $X-\delta$. The sum through $(X-\delta,g)$ is the sum through $(X,f)$, so it is not
occupied. Thus there is again a conflict of the first kind in column $X-\delta$, unless this column lies to
the left of column~$0$.

Call a class \emph{dirty} if one of its conflicts is at a square with a loss, and \emph{clean} otherwise. The
number of dirty classes of both kinds together is at most the sum of the losses of row~$f$. Indeed, if a
square serves both kinds, then a difference and a sum pass through it, while row $g$ has neither in this
column; so the column is occupied and the loss is~$2$. In a clean class the descent continues to the first
column $x_0$ of the class, $0\le x_0<\delta$, and there row $g$ has an occupied difference. That difference crosses
column $0$ in row $g-x_0$, which lies in $f+1,\dots,g$. Different classes give different rows. Each of these
rows is empty, which happens $\nu(g)-\nu(f)$ times, or it carries a side loss. The second kind is the mirror
image. In total
\[
  J\le(\text{losses of row }f)+(\text{side losses between }f\text{ and }g)+2(\nu(g)-\nu(f)),
\]
and Lemma~\ref{lem:rowloss} finishes the proof.
\end{proof}

Let $M_\delta$ be an upper bound for the number of empty columns in a class modulo $\delta$: we take
$M_\delta=2k/\delta+2+2/\delta$ if $\delta\le0.039n$, by Proposition~\ref{prop:classes}, and
$M_\delta=4k/\delta+1$, the number of all columns in a class, otherwise. A visible conflict of the first kind in
column $X$ of row $f$ comes from a difference on row $0$ in column $X-f$. Visible conflicts in one class
give squares of one class on row~$0$. Each of these is in an empty column or is a loss. Hence the number of
visible conflicts of $f$ and $g$ is at most
\begin{equation}\label{eq:price}
  K(f,g)=\min\bigl(2\nu(g)+\tau_g,\,2\delta\bigr)\,M_\delta+2l .
\end{equation}

\begin{theorem}[Rule T]\label{thm:T}
Let $0<f<g$ be empty rows of a good edge. Then
\[
  2k\ \le\ 2l+K(0,f)+K(0,g)+K(f,g)+2\nu(f)+2\nu(g)+(\tau_g-l).
\]
\end{theorem}
\begin{proof}
Every empty column needs a diagonal on row $0$, so at least $2k$ occupied diagonals meet row $0$ inside the
frame. Take a difference that meets row $0$ in column~$x$.
\begin{enumerate}
\item If $x+f>W$, it leaves the frame through column $W$ in row $W-x$, below $f$.
\item Otherwise it meets row $f$ in column $x+f$. If row $g$ has no sum in this column, rows $f$ and $g$
conflict.
\item If it has one, this sum meets row $0$ in column $x+f+g$. If that is beyond $W$, the sum leaves
through column $W$ in one of the rows $1,\dots,g$.
\item Otherwise consider row $g$ in column $x+f+g$. If it has no difference there, rows $0$ and $g$
conflict, with a sum below. If it has one, that difference meets row $0$ in column $x+f$.
\item If row $f$ has no sum in column $x$, rows $0$ and $f$ conflict. If it has one, that sum meets row $0$ in
column $x+f$.
\item In the remaining case a difference and a sum meet row $0$ in column $x+f$, and there is a loss.
\end{enumerate}
All these conflicts are visible, and different $x$ give different conflicts of each kind and different losses. The differences that
leave do so in the rows $0,\dots,f-1$, of which $\nu(f)$ are empty, and the sums in the rows $1,\dots,g$, of which
$\nu(g)$ are empty. In an occupied row each of them is a side loss. Sums on row $0$ are treated in the mirror
image, and they give the other kind of conflict for each pair. Adding up gives the claim.
\end{proof}

\paragraph{Example.} Let $n=2349$, $k=587$, and let the beginning be $(30,100)$ with $l=2$, $\tau=4$.
\begin{center}
\begin{tabular}{@{}lrrrl@{}}
\toprule
rows & $\delta$ & $J\le$ & $M_\delta$ & conflicts at most\\
\midrule
$0$ and $30$ & 30 & 6 & 41.2 & $6\cdot41.2+4=251.2$\\
$0$ and $100$ & 100 & 8 & 24.48 & $8\cdot24.48+4=199.8$\\
$30$ and $100$ & 70 & 8 & 18.8 & $8\cdot18.8+4=154.4$\\
\bottomrule
\end{tabular}
\end{center}
The right side of the theorem is at most $4+604+6+2=616$ in whole conflicts, but $2k=1174$. So no good edge
begins in this way.

\paragraph{What the rule leaves.}
Lemma~\ref{lem:runs} has a variant for the case that $g-f$ is small compared with $f$: if $e(g-f)\le f$ with an integer
$e\ge1$, then $J\le r+\lfloor r/e\rfloor$ for $r=2\nu(f)+\tau_f$, where $J$ now counts classes with a visible
conflict (\lean{lemma\_promezh}). With this variant, Rule T applied to other triples of rows shows
that the third empty row is at distance at most $586$ from row $0$, for every $k\ge587$ (\lean{tretya\_nizko}). So there are only $\binom{586}{2}=171\,405$
beginnings. Row $b$ need not be used as the third row. Starting from an empty row $a$ one goes up through the
heights $y$ and marks those for which the rule for $0,a,y$ gives no contradiction. Only marked heights
can be empty. If from some height on nothing is marked, there are too few empty rows, and row $a$ itself
cannot be empty. With these \emph{chains}, sharper forms of \eqref{eq:price} and of Lemma~\ref{lem:runs}, and a short
lemma for $b=2a$, a finite computation at $k=587$ excludes all beginnings except
\begin{itemize}
\item $1355+14$ of them if $l\le2$, and
\item $802+13$ of them if $l=3$, all contained in the first list.
\end{itemize}
All these quantities grow more slowly than $2k$, so the case $k=587$ suffices. The computation is carried out
inside the Lean kernel (\lean{pryzhok24}, \lean{pryzhok33}).

\section{Close rows}\label{sec:close}

\begin{theorem}\label{thm:beginnings}
For every violator there is a good edge whose beginning is not among the $1355$ pairs if $l\le2$, and not
among the $802$ pairs if $l=3$. All these pairs satisfy $6\le b\le155$.
\end{theorem}

\begin{proof}[Structure of the proof]
When the rows $0,a,b$ are close together there may be many conflicts, and one has to use how they are placed.
By the descent in Lemma~\ref{lem:runs} they form runs: runs with step $a$ for the rows $0,a$, with step $b$
for $0,b$, and with step $b-a$ for $a,b$. The number of runs of each step is bounded, because a run can begin
or end only at a loss or at a side of the frame. Almost every empty column belongs to one of the three
families.

If all runs are short, then there are few empty columns. A long run with step $a$ suppresses runs with step $b$ in its
neighbourhood, and conversely; a long run with step $b-a$ suppresses both. For instance, let $(a,b)=(5,7)$ and suppose that a run with step $5$ contains columns
$z-5$ and $z$. The difference on row $0$ in column $z-5$ is accompanied by a sum in column $z+7$. That sum
passes row $7$ in column $z$, so rows $0$ and $7$ do not conflict there and a run with step $7$ is
interrupted. To return, it needs a loss. Since there are at most three losses, runs with step $7$
survive in at most three of the seven classes. The other classes contain as many empty columns as any
class by Proposition~\ref{prop:classes}, and only the other two families can fill them. Those families are
almost equally distributed modulo~$7$, so they nearly fill the remaining three classes as well, and only a bounded
number of columns is left for step~$7$. For $(5,7)$ the resulting bounds are $73$
columns for step $5$, $419$ for step $7$, $318$ for step $2$ and $219$ for columns in two families or in none.
Their sum is $1029<1174$.

For $a=2$, for $b-a=2$ and for the pairs $(1,6)$ and $(5,6)$ this is not enough, and the second statement of
Proposition~\ref{prop:corner} is used. The argument works for one suitably chosen good edge. If all four edges have
two losses on their line and two at the sides, then every loss is next to a corner, and
the middle of row $0$ is undisturbed; otherwise another edge is better. In Lean: \lean{lemma\_o1} for the
choice of the edge, \lean{celaya\_net} and \lean{delit\_net} for coprime and non-coprime pairs.
\end{proof}

\begin{proposition}\label{prop:auto}
No good edge of a violator begins with one of the fourteen pairs with $b\le5$ or
$(2,6),(4,6),(2,8),(6,8)$.
\end{proposition}
\begin{proof}[Structure of the proof]
A finite automaton reads row $0$ from left to right and remembers the last $b$ columns. Differences, sums and
empty columns receive points depending on their residue class. Proposition~\ref{prop:classes} and its
counterpart for diagonals give a lower bound for the number of points a violator must collect. The automaton
shows that, with at most three losses, this many points cannot be collected. Its tables were found by a
program, but the program need not be trusted: the Lean kernel checks every transition (\lean{gotovye}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that $2k+1$ queens dominate the board and $n\ge2349$, so $k\ge587$. (A dominating set with fewer
queens can be enlarged.) By Theorem~\ref{thm:parity} the placement is a violator. By Section~\ref{sec:T}
and Proposition~\ref{prop:auto}, the beginning of every good edge lies in the list of $1355$ pairs if $l\le2$
and in the list of $802$ pairs if $l=3$. By Theorem~\ref{thm:beginnings} there is a good edge for which this
is not so.
\end{proof}

\section{Below the threshold}\label{sec:below}

For boards below the threshold we have only examples. The repository contains placements of $(n+1)/2$ queens
for $342$ boards with $n=4k+1$, the largest being $n=2033$. Together with earlier placements, among them those of \"Osterg{\aa}rd and Weakley~\cite{OW},
Neuhaus~\cite{Neuhaus}, Kong~\cite{KongOrth} and Davies~\cite{Davies}, they cover every $n=4k+1\le1385$. Each of our $342$ placements was checked on all squares by two separate programs; they are not
part of the Lean development. All of them satisfy the parity condition. Of the $212$ boards from $1501$ to $2345$,
$29$ are solved. For $149$ of them, programs using exact arithmetic exclude placements with the parity condition; this,
too, is outside Lean. The remaining $34$ are open. Violators
exist on the board of side $17$; exhaustive search finds none for $n=21,25,\dots,41$.

\begin{figure}[ht]
\centering
\includegraphics[width=.5\textwidth]{queens-2033.pdf}
\caption{A dominating set of $1017$ queens, shown as dots, on the board of side $2033$.}
\end{figure}

\section{Formal verification}\label{sec:lean}

The proof is formalised in Lean~4.37.1 with Mathlib~v4.37.1; the code and instructions are at
\url{\repo}, folder \texttt{lean}. This paper describes commit
\href{\repo/tree/0edb49fae70d5fc5d1c9ebc35fdc0b06fc39cba7}{\texttt{0edb49f}}. The part needed for Theorem~\ref{thm:main} has about $26\,000$ lines in
$129$ files. The file \texttt{Challenge.lean} contains only the statement displayed in
Section~\ref{sec:intro}, and \texttt{Solution.lean} its proof. The following was checked.
\begin{itemize}
\item The theorem depends only on the standard axioms \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}. In particular there is no \lean{sorry} in the proof and no use of \lean{native\_decide}.
\item The program \texttt{lake comparator} confirms that \texttt{Solution.lean} proves the statement in
\texttt{Challenge.lean}. The Lean kernel and two independent kernels, \texttt{nanoda} and \texttt{con-ron},
accepted the exported proof. We first ran this on our own machine without the optional sandbox. The
verification workflow of the Palomar registry then repeated it with the sandbox, on machines that are not ours, and
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/53527252495}{succeeded}. This is a mechanical
check, not a review.
\item \texttt{leanchecker} accepted every module separately.
\end{itemize}
A build from scratch takes about three minutes on $20$ cores. The file \texttt{lean/HOW-TO-READ.md} explains
the proof step by step and lists where each lemma is found. The names of the lemmas are transliterated
Russian. Detailed proofs of Propositions~\ref{prop:classes}, \ref{prop:corner} and \ref{prop:auto} and of
Theorems~\ref{thm:parity} and~\ref{thm:beginnings} are in the repository, as Lean code and, except for the
automaton, as texts; the text for Theorem~\ref{thm:parity} is available in English, the others are in Russian.

\section{How this work was produced}\label{sec:method}

\paragraph{Roles.} The author chose the problem, set the goals and the order of work, passed tasks between
the systems, and decided what to publish. The author is not a professional mathematician. The mathematical
arguments, the programs, the Lean code and the text of this paper were produced by AI models: Claude
Opus~5.6 (Anthropic) and Gemini 4 Neon (Google). Gemini found the proof of Theorem~\ref{thm:parity}, several of the earlier,
larger thresholds, the inequality behind the second-moment comparison in Proposition~\ref{prop:corner}, and key
ideas for Theorem~\ref{thm:beginnings}, among them counting the runs of all three steps together. Claude checked and simplified these arguments, found the rest of the proof of the
second case, and wrote all the Lean code.

\paragraph{Human understanding.} No human has checked the complete proof. The author has read an
account of it and understands parts of it, but has not verified it. What a reader has to trust is the statement in \texttt{Challenge.lean}, which
is a few lines long, and the Lean system. The informal account in this paper was written by an AI model from the
formal proof and from the longer texts. Where it differs from the Lean code, the Lean code is authoritative. There
has been no peer review.

\paragraph{Literature.} The literature search was done by AI models. The statements cited from
\cite{KongOrth,KongLimit,Korsky,BB,Davies,Dubiel} were taken from the papers themselves; their proofs were not checked. The older results
are quoted from these papers.

\paragraph{Invitation.} We would be grateful for human readers. Section~\ref{sec:T} is self-contained apart
from Proposition~\ref{prop:classes} and is a good place to start.

\end{document}